\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.13in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage{microtype,tikz}
\definecolor{ink}{RGB}{25,63,102}
\definecolor{accent}{RGB}{150,53,31}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage[capitalize]{cleveref}
\hypersetup{pdfauthor={Ivan Reznikov},pdftitle={Sparse Halves of Graphs Homomorphic to the Clebsch Graph}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\Cl}{\mathcal C}
\newcommand{\boxcheck}{\texttt{erdos128\_clebsch}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Sparse halves of Clebsch blow-ups]{Sparse Halves of Graphs\\Homomorphic to the Clebsch Graph}
\author{Ivan Reznikov}
\date{17 December 2026}
\begin{document}
\begin{abstract}
We prove the Erd\H{o}s--Rousseau sparse-half conjecture for every graph
admitting a homomorphism to the Clebsch graph. More precisely, for any
nonnegative vertex weights of sum one, a selection of mass one half
has unordered edge cost at most $1/50$. Equality in the minimum
characterizes the complete balanced blow-ups of the pentagon and the
Petersen graph on the positive support. The proof uses the five
coordinate matchings, ten selections based on a pentagon, and an
integer certificate for the region between the two extremal models.
We also determine the exact extremal value under an upper bound
on the independence ratio between $5/16$ and $8/25$. Its three
pieces follow from the geometry of the neighborhood deficits.
The $1/50$ bound and its equality cases persist in triangle-free
graphs when edges of total weight at most $10^{-15}$ violate the map.
In this larger class we also prove linear stability near equality.
We give a sufficient finite test for the unrestricted conjecture
with stability. The test itself remains open.
\end{abstract}
\maketitle

\section{Introduction}

The sparse-half conjecture of Erd\H{o}s and Rousseau \cite{erdos,tracker}
asks whether every triangle-free graph on $n$ vertices has
$\lfloor n/2\rfloor$ vertices spanning at most $n^2/50$ edges.
The Clebsch graph is an obstruction to some of the methods developed
for this problem. For example, it gives equality in the four-cycle
inequality of Razborov \cite[Theorem 3.1(a)]{raz}. Yet its own eight-vertex
minimum is only four edges, or $1/64$ in units of $n^2$.
The challenge is to understand what happens when the sixteen class
sizes vary. Both familiar sharp examples of the conjecture
occur within this one family.

For a finite simple graph $G$ and a probability vector $w$ on $V(G)$
write
\[
  e(f)=\sum_{\{u,v\}\in E(G)} f_u f_v,\qquad
  \beta(G,w)=\min\left\{e(f):0\le f\le w,\ \sum_{v} f_v=1/2\right\}.
\]
The constraints on vectors are coordinatewise. We allow part of a
vertex weight to be taken. An edge contributes once. A balanced
blow-up of a graph $H$ has independent vertex classes indexed by $H$,
of equal total weight, and all edges and only edges prescribed by $H$
between the classes.

\begin{theorem}\label{th:cl}
Let $G$ have a graph homomorphism to the Clebsch graph $\Cl$.
For every probability vector $w$ on $V(G)$,
\[
                 \beta(G,w)\le 1/50.
\]
Equality holds if and only if the positive support is a balanced
blow-up of $C_5$ or of the Petersen graph.
\end{theorem}

\begin{corollary}\label{cor:unweighted}
For every such $G$ of order $n$, there is a set of $\lfloor n/2\rfloor$
vertices inducing at most $n^2/50$ edges. For $n>0$, equality of the
minimum with $n^2/50$ occurs precisely for balanced blow-ups of these
two graphs with $10\mid n$.
\end{corollary}

A map $\pi:V(G)\to V(\Cl)$ has \emph{defect}
\[
  \sum_{\{u,v\}\in E(G):\,\{\pi(u),\pi(v)\}\notin E(\Cl)}w_uw_v .
\]
This includes edges within fibres. Measure changes to a graph by the
sum of weight products over unordered pairs whose adjacency changes.

\begin{theorem}\label{th:robust}
Suppose $G$ is triangle-free and has a map to $\Cl$ of defect at
most $10^{-15}$. Then the bound and equality statement of
\cref{th:cl} hold. If $\beta(G,w)\ge1/50-10^{-15}$, then, allowing
vertices to split into independent twins of the same combined mass,
one can obtain a balanced pentagon or Petersen blow-up on the positive
support by changes of weight at most $20000(1/50-\beta(G,w))$.
\end{theorem}

Thus \cref{cor:unweighted} also applies to triangle-free graphs
that map to $\Cl$ after at most $10^{-15}n^2$ edge deletions.
The constant is a sufficient radius. Simply restoring the deleted
edges after finding a half would lose the sharp bound.

\subsection{Precedents}
Razborov proved the bound for strongly regular graphs
\cite[Theorem 3.5]{raz}. The uniform Clebsch calculation is also
given by Eriksson \cite[Theorem 3.3]{eriksson} using an induced $2K_2$.
The research draft \cite{clebsch} uses the coordinate matchings
and proves the conjectured bound for at most six exceptional sizes,
for arbitrary sizes on a site, its five neighbors and one other site
with the remaining nine equal, and for
positive weights with maximum-to-minimum ratio at most
$(24+5\sqrt{21})/17$. Here all sixteen weights can vary independently
subject to their sum. N\'u\~nez Gallego-Albertos also treats
near-uniform fibres \cite[Proposition 7.1]{ngcayley} and hosts of
order at most eleven \cite[Section 2]{nginertia}. The Clebsch graph
has five negative adjacency eigenvalues, outside the range of
\cite[Theorem 1.1]{nginertia}. Rigidity at independence ratio $2/5$
is known \cite[Theorem 1.1]{ngrigid}. Here the ratio itself follows
from equality. The sharp profile of \cite{ngpet} constrains the
minimum edge weight inside the parts of an arbitrary bipartition.
Our profile constrains independent mass. For stability close to the
Petersen graph see also \cite{ny,ngpet}. In \cref{sec:robust} we
start with a map that may have many missing pairs over host edges
and give an explicit radius for errors in the opposite direction. Bedenknecht, Mota, Reiher and Schacht \cite{bmrs}
treat all graphs mapping to an Andr\'asfai graph. Bispo, Mendon\c ca
and Mota \cite{bmm} prove the conjecture for minimum degree greater
than $n/3$. The Clebsch graph itself has degree $5$ on $16$ vertices,
so even its balanced blow-ups fall below that threshold. Our result concerns
a different homomorphism class. It leaves the conjecture for arbitrary
triangle-free graphs open.

The uniform example also raises a quantitative question. How fast
can the minimum increase if one allows the independence ratio to
rise above $5/16$? In \cref{sec:profile} we obtain a sharp answer
up to ratio $8/25$. The increase is initially quadratic. A short
interval with a different extremal weighting separates the first
and last pieces of the answer.

\subsection{Reduction to the host}
We use the model of $\Cl$ on the even binary words of length five,
with adjacency at Hamming distance four. The five generators each
preserve one coordinate. The sum of two different generators has
weight two, so the graph is triangle-free. This is equivalent to the
four-bit model with generators the unit vectors and their sum, since
any four of the five generators form a basis and their sum is the fifth.

A homomorphism to $\Cl$ partitions the vertices into independent
fibres. Sum the weights in each fibre and complete all edges between
fibres over adjacent sites. Any selection on $\Cl$ lifts by taking a
fraction $f_i/w_i$ of each fibre of positive total mass $w_i$ and
zero from all other fibres, with at most the same cost.
It therefore suffices for the bound to work on $\Cl$. We call its
vertices \emph{sites}. For the rest of the proof on the host multiply
all weights by ten. The total mass is now ten. A half has mass five
and the critical cost is two. Our standing assumption is
\begin{equation}\label{eq:stand}
                    e(f)\ge 2\quad\text{for every half }f.
\end{equation}
We will determine all such weights.

The argument has two local parts. Near the Petersen graph we exploit
the loss from trimming unbalanced matchings. Near a pentagon we first
take a whole neighborhood, then allow two sites to share the last
part of the required mass. The remaining systems admit finite
contradictions by positive linear combinations of quadratic inequalities.
We describe every inequality and the verification of these combinations.

\section{Initial restrictions}

Write $\alpha$ for the largest mass of an independent set in the
mass-ten units. We have
\begin{equation}\label{eq:caps}
               \alpha\le 4,\qquad \max_i w_i\le 2 .
\end{equation}
For the first assertion $\alpha\ge5$ is impossible. When $4<\alpha<5$,
Razborov's inequality \cite[Theorem 3.6]{raz} gives a half of cost
at most $\alpha(5-\alpha)/2<2$. To apply it to rational weights,
replace each site by independent copies of equal individual weight
and take an even common multiple. Project the half to the sites.
For real weights approximate by rational vectors of the same total
mass. The maximum of finitely many independent masses is continuous.
A convergent subsequence of selections gives the same inequality
at the limit.

The second assertion also follows from the fixed-mass theorem of
N\'u\~nez Gallego-Albertos \cite[Theorem 1.1]{ngmass}. We give the
short argument needed here. Suppose that a site has mass $s>2$
and put $t=5-s$. Its exterior nonneighbors have mass at least
$t+1\ge 4t/3$. Normalize this restriction to mass four. Every
neighborhood in it is independent and can accompany the original
site. Thus the new maximum degree is at most
$4(4-s)/(t+1)\le2$. By the next lemma take mass three there and
multiply the selection by $t/3$. It fits the original capacities.
Together with the site it costs at most $2(t/3)^2<2$.

\begin{lemma}\label{lem:three}
A triangle-free graph of total mass four and maximum weighted degree
at most two admits a selection of mass three costing at most two.
\end{lemma}
\begin{proof}
Write $d_i$ for the degrees and $F$ for the total cost. If $F\le8/3$,
take three quarters of every weight. Otherwise put
$S_i=\sum_{j\sim i}w_j d_j$. Removing a proportional unit from a
neighborhood of mass $d_i\ge1$ saves $S_i/d_i$, since it is independent.
If all these deletions fail, $S_i<d_i(F-2)$ at every such site.
For $d_i<1$ we have $S_i\le2d_i$ and
\[
 Q=\sum_{d_i<1}w_i d_i\le\sum_i w_i(2-d_i)=8-2F\le F.
\]
Some positive mass has degree at least one. As $F\le4$, Cauchy's
inequality gives the contradiction
\[
 F^2\le\sum_i w_i d_i^2=\sum_i w_i S_i
 <2F(F-2)+(4-F)Q\le F^2.\qedhere
\]
\end{proof}

\section{Matching cuts and the Petersen graph}\label{sec:small}

For each of the five coordinates $i$, fix its heavier bit value,
breaking a tie arbitrarily. Its eight sites have mass $5+t_i$, with
$t_i\ge0$. Both bit sides induce perfect matchings. For instance, this
gives the upper bound of four edges in the uniform example. With at most
three edges, eight sites would contain five independent sites. Such a
five-set is a neighborhood. Indeed, after translating one member to
zero the other four are pairwise intersecting pairs, hence form a star.
Every other site sees at least two members of that neighborhood, giving
at least six edges, a contradiction.

Denote the cost of the heavier matching by $E_i$ and that of the other by $F_i$. Write
$E=\sum E_i$, $F=\sum F_i$ and $T=\sum t_i$.

\begin{lemma}\label{lem:bits}
For any transversal of the heavier matching, of mass $M$, one has
\begin{align}
 E_i&\ge2+\frac{2t_i}{5-M}
 \ge 2+\frac{8t_i(k-5+M)}{k^2}\qquad(k>0), \label{eq:bit}\\
 F_i&\ge 2-\frac{t_i(5-t_i)}{2},\qquad E_i+F_i\ge3.
 \label{eq:low}
\end{align}
Let $\delta_i$ denote the sum of absolute differences of endpoint
weights over the four heavy edges and put $r_i=t_i+\delta_i$. Then
\begin{equation}\label{eq:extra}
 E_i\ge2+\frac{4t_i}{5-r_i}\ge2+\frac45t_i.
\end{equation}
\end{lemma}
\begin{proof}
A transversal and its complement in the matching are independent.
Thus $1+t_i\le M\le4$. Take all of the transversal and fraction
$(5-M)/(5+t_i-M)$ of the complement. This proves the first inequality
of \eqref{eq:bit}. The second uses the tangent to the reciprocal at
$k/2$. Taking the larger endpoints gives $M=(5+r_i)/2$, hence
\eqref{eq:extra}.

The endpoints of any heavy edge partition the light side by their
neighborhoods. Each sees four light sites and the two sets are disjoint.
Choose the endpoint seeing less light mass on each edge. This gives
an independent transversal of mass at least $1+t_i$. Add $t_i$ from
it to the light side at unit cost at most $(5-t_i)/2$. This gives the
bound on $F_i$. For $t_i\ge1$ we have $E_i\ge3$. For $0\le t_i\le1$,
the stated bounds imply
\[
 2(5-t_i)(E_i+F_i-3)\ge(1-t_i)(t_i^2-9t_i+10)\ge0.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:small}
Under \eqref{eq:stand}, if every site weighs at most $m=101/100$,
the positive sites form the Petersen graph with all ten weights equal
to one.
\end{lemma}
\begin{proof}
Use the word of the five heavier bit values as a center if it is even,
and its complement otherwise. Denote the weight of the center by $z$,
the weight at the neighbor preserving bit $i$ by $y_i$, and the weight
at the word obtained by flipping just $i,j$ by $x_{ij}=x_{ji}$. Put
\[
  Y=\sum_i y_i,\quad D=Y-z,\quad X=\sum_{i<j}x_{ij}=10-D-2z,
  \qquad s_i=\sum_{j\ne i}x_{ij}.
\]
The ten pair sites induce the Petersen graph, with disjointness
adjacency. Write $P$ for their cost.

If the word of heavier bits is odd, the heavy edges for $i$ join
$y_j$ to $x_{ij}$ for $j\ne i$. Hence $s_i=5-Y+y_i+t_i$,
$T=2D-5$ and $E=\sum_i y_i s_i$. By \eqref{eq:extra},
\[
 10\le (5+m)Y-Y^2+(m-4/5)(2Y-5)
       \le 6.43^2/4-1.05<10,
\]
a contradiction. All decimals in the proof are exact.

In the even case $s_i=5-Y+y_i-t_i$, $T=5-2D$ and
\begin{equation}\label{eq:even}
 E=zY+P,\qquad
 10-\tfrac52 T\le F=\sum_i y_i s_i\le (5+m)^2/4 .
\end{equation}
Indeed, for coordinate $i$ the heavy edges consist of the center
paired with $y_i$ and the three Petersen edges avoiding $i$.
The bound on $F$ gives $D\le2.32$.

Let $K=26/25$ and $R=\sum_i\delta_i$. Taking the larger endpoints
and completing arbitrarily in the matching costs at most
$m(5-r_i)/2$, so $r_i\le5-4/m<K$. Thus
$R<5K-T=0.2+2D$. For any $i$, with $v=1-\delta_i/K>0$, one has
$t_i\le v r_i$, hence $t_i r_i\ge t_i^2/v\ge2t_i-v$.
Using $4/(5-r_i)\ge(3+r_i)/4$ in \eqref{eq:extra} and summing gives
\begin{equation}\label{eq:tangent}
 E\ge 15-2.5D+R/(4K),\qquad E\ge14-1.6D .
\end{equation}

Suppose first $D\le0.1$, so $R<0.4$. The largest and smallest pair
weights differ by at most $R/3$. Indeed each nontrivial cut of
the Petersen graph has size at least three. On the smaller shore of
size $k\le5$, girth five gives at most $0,1,2,3,5$ internal edges,
respectively. Sum the cut sizes of successive level sets times
the corresponding differences in weight. The resulting total
variation is at most $R$, since each Petersen edge is counted in
one heavy matching. The variance of numbers in an interval is at
most one quarter of its squared length, by comparison with the
midpoint. By cubic regularity,
\[
 P\le\tfrac32\sum_{i<j} x_{ij}^2\le 0.15X^2+5R^2/12 .
\]
Subtract this upper bound and $zY$ from the first bound of
\eqref{eq:tangent}. We obtain
\[
 0\ge D/2-0.15D^2+z(6-1.6D-1.6z)+R/(4K)-5R^2/12 .
\]
Since $-0.1<D\le0.1$, $D\ge-z$ and $z\le m$, the right side is
nonnegative, vanishing only at $D=z=R=0$. All ten pair weights
are then equal to one, as required.

It remains to exclude $0.1\le D\le2.32$. The deficits $m-x_{ij}$
have sum $H=10m-X$. By the weighted Mantel inequality their cost
is at most $H^2/4$. For completeness, if the cost of a triangle-free
weighting of mass $H$ is $Q$, its endpoint degrees sum to at most
$H$ on each edge. Summing and applying Cauchy gives
$4Q^2\le H\sum w_i d_i^2\le H^2Q$. Expanding in the deficits gives
\[
 E\le U(D,z):=z(z+D)+15m^2-3mH+H^2/4 .
\]
This is convex in $z$ and in $D$ separately. For $D=0.1,1.5,2.32$,
the larger of $U(D,0)$ and $U(D,m)$ is respectively
$14.7055,11.0935,10.14$. On the first interval these values are
strictly below $15-2.5D$, and on the second below $14-1.6D$.
Convexity contradicts \eqref{eq:tangent} on both intervals.
\end{proof}

\section{Pentagon selections}\label{sec:pentagon}

Choose a heaviest site and a heaviest pentagon through it. Relabel
the five symbols cyclically and translate the origin so that
\[
 c_i=x_{i,i+1},\quad a_i=y_{i+3},\quad b_i=x_{i+2,i+4}
 \qquad (i\in\mathbb Z/5\mathbb Z),
\]
where the $c_i$ form the chosen pentagon, $c_0$ is the chosen site,
and $c_1\ge c_4$. The new center $z$ need not be the center of
\cref{sec:small}. As before, we use the same letter for a site
and its mass. The five edge steps of a pentagon use the five
generators once each. Indeed, their sum is zero, so each bit is
preserved an odd number of times. Thus translation and coordinate
permutation carry any rooted oriented pentagon to the given one,
whose edges have step two on the indices. Reversal allows the final
comparison of $c_1,c_4$. Replacing $c_i$ by $a_i$ gives another
pentagon. The choices of the pentagon and of $c_0$ imply
\[
             a_i\le c_i \quad\text{for all }i.
\]
Write $p_i=c_i+a_i$, $B=\sum b_i$ and $W=B+z$.

\subsection{Completing a neighborhood}
Let $i,j,t,g,h$ be the cyclic order starting at $i$, with step $1$
or $-1$. There are ten such orders. The neighborhood of $c_g$ has
mass $p_i+p_j+b_g=4-u_g$, where $u_g\ge0$ by \eqref{eq:caps}.
Take this neighborhood, $b_h$ and $z$. The remaining mass needed
is
\begin{equation}\label{eq:r}
  r=1+u_g-b_h-z=p_t-1-u_j+b_i+b_t .
\end{equation}
For the second expression use the total mass ten and
$p_g+p_h+b_j=4-u_j$, the neighborhood mass of $c_j$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=1cm,
 site/.style={draw=ink,circle,minimum size=8mm,inner sep=0pt,fill=white},
 add/.style={site,draw=accent,fill=accent!7},
 last/.style={site,draw=ink,fill=ink!10}]
\draw[draw=ink!55,dashed,rounded corners=5pt] (-0.68,0.64) rectangle (7.5,1.8);
\node[ink,anchor=west] at (7.65,1.22) {$N(c_g)$};
\node[site] (cj) at (0,1.22) {$c_j$};
\node[site] (aj) at (1.7,1.22) {$a_j$};
\node[site] (ai) at (3.4,1.22) {$a_i$};
\node[site] (bg) at (5.1,1.22) {$b_g$};
\node[site] (ci) at (6.8,1.22) {$c_i$};
\node[add] (z) at (2.1,-0.45) {$z$};
\node[add] (bh) at (4.25,-0.45) {$b_h$};
\node[last] (ct) at (6.8,-0.45) {$c_t$};
\node[last] (at) at (5.1,-1.7) {$a_t$};
\draw[accent,thick] (aj)--(z)--(ai)--(bh)--(bg);
\draw[ink,thick] (ci)--(ct) (at)--(ci) (at)--(z) (bg)--(at);
\draw[ink,thick,preaction={draw=white,line width=2.8pt}]
 (ai) to[out=-10,in=140] (ct);
\end{tikzpicture}
\caption{The nine available sites and every edge among them. Take the
five sites in the dashed rectangle and the two sites $z,b_h$ in full.
Split the last $r$ units between $c_t$ and $a_t$.}
\label{fig:choice}
\end{figure}

If $0\le r\le p_t$, take $l$ from $a_t$ and $r-l$ from $c_t$. By
\cref{fig:choice}, the excess cost over two is
\begin{align}
  d+l(z+b_g-a_i),\qquad
  d&=(a_i+b_g)b_h+(a_i+a_j)z+p_i r-2, \label{eq:cost}\\
  \max(0,r-c_t)&\le l\le\min(a_t,r).\notag
\end{align}
At the lower endpoint, $l\le a_t$ and also
\[
       2l\le u_g+b_i+b_t.
\]
Indeed $2c_t\ge p_t$ and $2r-p_t=u_g-u_j+b_i+b_t-b_h-z$.
At the upper endpoint $l\ge a_t/2-b_h-z$, since $a_t\le2$ and
$r\ge1-b_h-z$. Consequently \eqref{eq:stand} requires
\begin{equation}\label{eq:cycle-ineq}
         2d+L(z+b_g)-H a_i\ge0
\end{equation}
for each of the five pairs
\[
 (L,H)\in \{2a_t,u_g+b_i+b_t\}\times\{0,2(r-c_t)\}
       \ \cup\ \{(2a_t,a_t-2b_h-2z)\}.
\]
The two factors $L$ and $H$ bound $2l$ from above and below,
respectively, for the same endpoint.

\begin{lemma}\label{lem:pentagon}
If $W\le1/5$ under \eqref{eq:stand}, the positive support is a
balanced blow-up of a pentagon.
\end{lemma}
\begin{proof}
Put $v_i=2-p_i$. We have $v_i+v_j=u_g+b_g$ and
$\sum u_i=B+2z$. An alternating sum round the cycle expresses
$2v_i$ as a signed sum of the five $u_k+b_k$. Thus $\abs{v_i}\le W$,
so $a_i\le1.1$. Both expressions for $r$ in \eqref{eq:r} now
give $0.8\le r\le p_t$. Let $q_i=\max(0,a_i-0.2)\le0.9$ and
$P=\sum_i q_{i-1}q_{i+1}$.

The cheaper endpoint in \eqref{eq:cost} gives excess at most
\[
 d+\tfrac12(u_g+b_i+b_t)(b_g+z)-\tfrac8{11}q_i q_t .
\]
When $a_i\le0.2$ use the lower endpoint. Otherwise the upper one
is at least $(8/11)a_t$, and $a_i-b_g-z\ge q_i$.
Summing the ten bounds yields
\begin{align}
 0\le{}&
 \sum_i b_i\big(2-c_{i-1}-c_{i+1}+\tfrac32(B-b_i)\big)
 \label{eq:sum}\\[-2pt]
 &{}+z\Big(6-2\sum_i(c_i-a_i)+3B+2z\Big)
      -\sum_i u_i^2-\tfrac{16}{11}P.\notag
\end{align}
To see this, write $d=p_i(1+u_g)-b_h(c_i-b_g)-z(c_i-a_j)-2$.
The sum of the first terms is $\sum_g(4-u_g-b_g)(1+u_g)$.
The mixed terms in $b_g u_g$ cancel. The terms involving only
products of two $b$'s are
\[
 3\sum_i b_i b_{i+1}+\sum_i b_i b_{i+2}
 \le\tfrac32\Big(B^2-\sum_i b_i^2\Big).
\]
This gives \eqref{eq:sum}. The first parentheses are at most
$-0.9+q_{i-1}+q_{i+1}$, since $c_i\ge1.6-q_i$.
Those multiplying $z$ are at most $-9+4\sum q_i$, since
$\sum p_i=10-W$ and $a_i\le0.2+q_i$.
For $x,y\in[0,0.9]$ one has $x+y\le0.9+(10/9)xy$.
Apply this to each pair $q_{i-1},q_{i+1}$ to obtain
\[
  0\le-\sum_i u_i^2+
       \left(\tfrac{10}{9}(B+2z)-\tfrac{16}{11}\right)P\le0.
\]
Thus all $u_i$ vanish, $B=z=0$, and $p_i=2$ for all $i$.
The ten tests now have $r=1$. At the upper endpoint the cost is
$2-a_i\min(1,a_t)$, forcing $a_i a_t=0$ whenever the indices
differ by two. Group $a_i$ with $c_i$. The only edges that could be
missing between adjacent groups are those between two $a$ sites.
Their product weights vanish, which proves the assertion.
\end{proof}

\section{The remaining weights}\label{sec:cert}

\begin{lemma}\label{lem:middle}
Condition \eqref{eq:stand} is impossible if $c_0\ge101/100$ and
$W\ge1/5$ for the pentagon chosen in \cref{sec:pentagon}.
\end{lemma}

\begin{proof}[Proof with an integer certificate]
Use the file \boxcheck\texttt{.json} supplied with the proof.
We give the full verification procedure. Each case is excluded by a
quadratic polynomial whose sign follows in two incompatible ways.
The coefficients in the certificate are integers.

\smallskip
\noindent\textit{Linear inequalities.}
Index the sixteen sites by $0,\ldots,15$. Read the low four bits
of each index in increasing order and append their parity.
Write $w(S)=\sum_{i\in S}w_i$. Use the following nonnegative affine
forms, in order, for each of the 32 choices of heavier bit values.
Within a family order sites increasingly and sets lexicographically
by their increasing tuples.
\begin{enumerate}
\item $1,w_0,\ldots,w_{15}$, then $2-c_0,100c_0-101$.
\item $c_0-w_v$ for each site other than the chosen one, then $c_1-c_4$.
\item $w(C)-w(C')$, with $C$ the chosen pentagon and $C'$ each other
pentagon through its site $c_0$.
\item $4-w(S)$ for all maximal independent sets of size four and then
those of size five.
\item $t_i$ for the five coordinates in order, then $c_i-a_i$ for
$i=1,\ldots,4$, then $5W-1$.
\end{enumerate}
All assertions follow from the hypotheses, \eqref{eq:caps} and the
choices of labels. We use \emph{all} bit patterns, so ties cause no
difficulty. Append forms stipulated below for each region and branch.

\smallskip
\noindent\textit{Quadratic inequalities.}
For each bit $i$, in order, use
\[
  2F_i+t_i(5-t_i)-4,\qquad E_i+F_i-3,\qquad 5E_i-10-4t_i
\]
followed by
\[
       k^2(E_i-2)-8t_i\big((k-5)+M\big)
\]
for each transversal and $k=2,3,4,5$ in that order. Order the four
edges by their increasing pairs and choose the endpoints in binary
order, smaller first, varying the last edge fastest.
These 335 forms are nonnegative by \cref{lem:bits}.

\smallskip
\noindent\textit{Regions.}
For a bit pattern either use the whole system or cover it by
21 systems. List $r,p_t-r$ for the ten tests of \cref{sec:pentagon},
in increasing starting index $i$ and steps $+1,-1$ in this order.
The first system appends these twenty nonnegative affine forms and
the five quadratic forms of \eqref{eq:cycle-ineq} for each order.
Take the displayed $L$ values in order, varying $H$ faster, and
then the singleton pair. Each of the next twenty systems appends the
negative of just one of the twenty affine forms and uses only the
original quadratic list. This covers all cases, including all
boundaries. Each node of a binary split appends an integer affine
form $f$ for its first child and $-f$ for its second.

\smallskip
\noindent\textit{Verification at a leaf.}
Form the given positive integer combination $Q$ of quadratic
premises, products of two nonnegative affine premises, and squares of
arbitrary integer affine forms. It must satisfy $Q\ge0$. Replace the
constant $1$ by $\sum_i w_i/10$. For a product of two affine forms
$x,y$, put $X_i=x_0+10x_{i+1}$ and $Y_i=y_0+10y_{i+1}$, writing
coefficients constant first. The symmetric matrix
\[
                 M_{ij}=X_iY_j+X_jY_i
\]
then satisfies $w^\top M w=200xy$. Apply this operation linearly to
$Q$. In every leaf, every entry is strictly negative. Since
$\sum_i w_i=10$ and $w_i\ge0$, this implies $200Q<0$.

\smallskip
\noindent\textit{Exact check.}
The outer array orders bit patterns by their integers $0,\ldots,31$,
using the least significant bit first. Each cover is an array of one
or 21 trees. An internal node is $[f,\text{left},\text{right}]$.
A leaf is a singleton array containing its list of terms.
A term $[n,i,j]$ specifies a product of linear premises and $[n,k]$
a quadratic premise. The indices start at zero. A term $[n,f]$ with
a 17-entry array $f$ specifies a square. The coefficient is $n$.
The checker reconstructs the premises from the graph and checks
the 136 lower-triangular entries at each leaf with integer arithmetic.
The counts are given in \cref{tab:cert}.
\begin{table}[ht]
\centering
\caption{Size of the certificate for \cref{lem:middle}.}\label{tab:cert}
\begin{tabular}{lr@{\qquad}lr}
\toprule
Root systems & 512 & Products of linear premises & 66,711\\
Binary splits & 154 & Quadratic premises & 9,049\\
Leaves & 666 & Squares & 8,752\\
Maximum depth & 7 & Total terms & 84,512\\
\bottomrule
\end{tabular}
\end{table}
This excludes the remaining region.
\end{proof}

\subsection{Finding the certificate}
For clarity, we describe how to search for such combinations.
Treat all products of two of the seventeen coordinates as variables
and impose the total-mass equation multiplied by each coordinate.
Maximize a common lower bound on the quadratic premises. Add violated
product inequalities and squares obtained by rounding directions of
negative eigenvalues of the matrix of products. For a surviving system
one can split along a direction of large variance in this matrix.
At a leaf use the dual multipliers as a guide to positive integer
coefficients. The search used floating point linear programming.
The verification procedure above is independent of every decision
made in that search.

\section{Equality, rounding and limitations}

\begin{proof}[Proof of \cref{th:cl,cor:unweighted}]
Assume \eqref{eq:stand}. If $c_0\le101/100$,
\cref{lem:small} gives the uniform Petersen graph. Otherwise
\cref{lem:middle} forces $W<1/5$, so \cref{lem:pentagon} gives a
balanced pentagon blow-up.

On both models, along any mass-preserving transfer between two
partially occupied sites the cost is concave. The quadratic
coefficient is $-1$ for an adjacent pair and zero otherwise. Moving
to an endpoint that does not increase cost leaves fewer partial
sites. Thus in the pentagon a minimum uses two whole classes of
mass two and one unit of a third. If the first two are independent,
the third sees at least one of them and can be chosen to see just one.
If they are adjacent, their cost alone is four. The minimum is two.

On the unit Petersen graph a minimum uses five sites. An independent
family of four two-element sets on five symbols is a star, since
a pairwise intersecting family without a common point lies in a
triangle. With at most one edge on five selected pairs, deleting
at most one pair would leave a four-star. Any fifth pair is disjoint
from two star members. Thus the minimum is again two, attained by
a star and one more pair.

Aggregate any graph mapping to $\Cl$ into its fibres. The preceding
argument gives the bound by lifting. If equality holds, the completed host must attain equality too.
Its positive sites are grouped as above. Each quotient, $C_5$ or
the Petersen graph, is edge-transitive.
Since the minimum is positive, every quotient edge has both ends
used with positive weight in some minimum. If an edge between
positive vertices in two prescribed adjacent classes is missing,
lifting this selection proportionally in each class gives strict
improvement.
Conversely complete balanced blow-ups preserve the minimum by summing
weights within each class. This proves \cref{th:cl}.

For $n>0$ use the uniform probability vector, transfer as above and
discard the single possible partial vertex. This gives
$\lfloor n/2\rfloor$ whole vertices and cannot increase the cost.
Equality with $n^2/50$ requires equality in the weighted theorem and
$50\mid n^2$, hence $10\mid n$. Conversely at such orders the
displayed minimizing choices can be taken integrally. The empty
graph needs no rounding.
\end{proof}

\subsection{Why cuts alone can miss the bound}
Even optimal trimming of a heavy bit side and optimal enlargement
of its opposite side can both fail. In mass-ten units let
$0<u<1/4$, put $c_i=c=2-u$, $a_i=u$, and give all other sites zero
weight. Each heavy side has excess mass $1-2u$ and one positive edge
joining two sites of weight $c$. Its best trimmed cost is
\[
 c(c-1+2u)=2+u-u^2 .
\]
The other side costs $2cu$. Among heavy sites of positive weight the
cheapest unit price into it is $c+2u$, on an endpoint of the positive
edge. The other two positive sites have prices $4$ and $2c$. One endpoint can supply the entire required mass, so the best
enlargement costs
\[
       2cu+(1-2u)(c+2u)=2+u-4u^2 .
\]
Both costs exceed two. Taking $l=u$ in the pentagon selections
uses both sides and gives cost $2-u^2$. The example is a subgraph of a balanced pentagon
blow-up, obtained by deleting the links between the $a$ sites.

It would be useful to replace the finite separation in
\cref{lem:middle} by a short structural argument. Another question
is whether a similar combination of matchings and induced pentagons
handles larger triangle-free hosts. No uniform bound on the number
of sites in a general counterexample is known here.

\section{The profile at small independence number}\label{sec:profile}

We can solve a second extremal problem for the same homomorphism
class. In this section the map must preserve every edge.
The argument is independent of the integer
separation in \cref{sec:cert}. Continue with total mass ten and write
$\Phi(a)$ for the supremum of the minimum half cost over graphs mapping
to $\Cl$ with maximum independent mass at most $a$. The reduction
to the host preserves this upper constraint. Indeed every independent
set of sites lifts to an independent union of fibres. Since the host
itself is allowed, it suffices to optimize there.

Every weighting has an independent set of mass at least $25/8$,
the average mass of the sixteen neighborhoods. We determine $\Phi$
on the full interval $[25/8,16/5]$. In probability units this is the
interval $[5/16,8/25]$ of independence ratios. Both endpoints have a
natural interpretation. The first forces the uniform Clebsch weighting.
At the second, one site disappears and the extremal weighting consists
of a Petersen graph with five independent vertices attached to its
five stars.

Put
\[
 h=(16a-50)/3,\qquad 0\le h\le2/5 .
\]
When $h>0$ define
\begin{align*}
 D&=\frac{33}{16}-\frac5{8h},\qquad
 Z_D=\frac{63}{64}+\frac D2,\\
 U(s)&=\frac{79}{64}-2.95s+1.75s^2,\\
 V_D(s)&=\frac{63}{64}-1.5D+(1.8+1.2D)s-2.16s^2 .
\end{align*}

\begin{theorem}\label{th:smallprofile}
We have $\Phi(25/8)=25/16$. For $0<h\le2/5$,
\begin{equation}\label{eq:profile}
 \Phi(a)=\frac{25}{16}+h^2\max\left\{Z_D,\
        \max_{0\le s\le0.08}\min\big(U(s),V_D(s)\big)\right\}.
\end{equation}
The value is attained with maximum independent mass exactly $a$.
On $\Cl$ the maximizing weights are unique up to translation,
except at the transition from the second piece to the third, where
there are two types described below.
\end{theorem}

The maximum has three pieces. First $U(0)$ prevails until $h=30/107$.
Next use the intersection $U(s)=V_D(s)$. Finally use $Z_D$.
The transition to the last piece occurs when all three are equal.
This happens at $0.077<s<0.078$ and $0.313<h<0.314$.
The transition parameter is the root of
$25-355s+406s^2-105s^3=0$ in this interval.
The corresponding independence ratios are $34/107$ and
approximately $0.3183696763$. All numbers in the formula are exact.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[black!60,->] (0,0)--(10.4,0) node[right] {$h$};
\draw[black!60,->] (0,0)--(0,4.35) node[above] {$\Phi(a)$};
\foreach \x/\lab in {0/0,2.5/0.1,5/0.2,7.5/0.3,10/0.4}{
 \draw (\x,0.06)--(\x,-0.06) node[below] {$\lab$};}
\foreach \y/\lab in {0/1.5625,0.75/1.60,1.75/1.65,2.75/1.70,3.75/1.75}{
 \draw (0.06,\y)--(-0.06,\y) node[left] {$\lab$};}
\foreach \y in {0.75,1.75,2.75,3.75}{
 \draw[black!15] (0.07,\y)--(10,\y);}
\draw[black!50,densely dotted] (7.009346,0)--(7.009346,1.940672)
 (7.826235,0)--(7.826235,1.994063);
\draw[ink,very thick] (0,0) .. controls (2.336449,0)
 and (4.672897,0.646891) .. (7.009346,1.940672);
\draw[accent,very thick] (7.009346,1.940672) -- (7.133963,1.949039)
 -- (7.262884,1.957610) -- (7.396330,1.966390) -- (7.534533,1.975388)
 -- (7.677746,1.984610) -- (7.826235,1.994063);
\draw[ink,very thick] (7.826235,1.994063)
 .. controls (8.550823,2.544449) and (9.275412,3.196428) .. (10,3.95);
\fill[accent] (7.009346,1.940672) circle (1.7pt)
 (7.826235,1.994063) circle (1.7pt);
\node[accent] at (5.5,3.25) {$U(s)=V_D(s)$};
\draw[accent,thin] (6.2,3.05)--(7.4,2.08);
\node[ink] at (3.2,1.20) {$U(0)$};
\node[ink] at (9.7,2.3) {$Z_D$};
\end{tikzpicture}
\caption{The exact profile in mass-ten units. The two outer arcs
are parabolic. The middle arc runs from $h=30/107$ to
$h\approx0.31305$. Labels denote the maximizing term in
\eqref{eq:profile}.}
\label{fig:lowprofile}
\end{figure}

\subsection{The simplex of neighborhood deficits}

Let $A$ be the adjacency matrix. Adjacent sites have no common
neighbor, and distinct nonadjacent sites have two. Thus
$A^2=3I-2A+2J$, where $J$ is the all-ones matrix.
If $h=0$ the degrees are all $25/8$, so the weights are all $5/8$
by this identity. The uniform calculation proves the assertion.
For $h>0$ use the probability vector
\[
 p=\frac{a\mathbf1-Aw}{3h}.
\]
It has nonnegative entries by independence of neighborhoods, and
its sum is one by regularity. Conversely every probability vector
$p$ occurs. In fact
\begin{equation}\label{eq:simplex}
 w=m\mathbf1-hg,\quad
 m=\frac58+\frac{7h}{16},\quad g=(2I+A)p.
\end{equation}
These weights have sum ten and degrees $a\mathbf1-3hp$.
They are nonnegative since $m\ge2h$. An independent set of five
is a neighborhood, and there is no larger one. All other independent
sets have mass at most $4m\le a$. This proves the claimed converse. In particular with
$R=(24+5\sqrt{21})/17$, every weighting here for
$h\le10(R-1)/(25R+7)$ satisfies $m/(m-2h)\le R$, so that
\cite{clebsch} already gives $1/50$ there. The exact value in
\eqref{eq:profile} is smaller. Beyond this threshold the point
mass choice of $p$ violates the ratio test.

\subsection{Concentration in the simplex}

Fix one coordinate. Let $H$ be the side of greater $p$-mass, write
$r=p(H)$ and let $\mathcal M$ be its matching. A column of $2I+A$
has sum three on $H$ if its index belongs to $H$ and four otherwise.
Consequently $w(H)=5+h(r-1/2)$. Put
\[
 Q_H=\sum_{uv\in\mathcal M}g_ug_v,\qquad
 b=\max_{uv\in\mathcal M}(p_u+p_v).
\]
Omit a pair attaining $b$ and choose a site of smallest $g$ on the
other three pairs. This value is at most $(1-b)/2$, since the total
there is $3(1-b)$. On each remaining pair the sum of the $g$'s
is at most $3r/2+1-r\le3/2$. Indeed its $p$-mass is at most $r/2$
and each outside column contributes one. Thus either endpoint has
weight at least $m-3h/2\ge h/2$. Remove $h(r-1/2)$ from the partner
of the chosen site. Expanding the cost by \eqref{eq:simplex} gives
\begin{equation}\label{eq:rough}
 \beta_{10}\le\frac{25}{16}
   +h^2\left(Q_H-\frac{49}{64}
                    +(r-1/2)\frac{1-b}{2}\right),
\end{equation}
where $\beta_{10}$ denotes the minimum half cost in the current units.

Here are useful entries of the symmetric matrix of $\sum_H Q_H$
in the variables $p$, summing over the five heavier sides. Its
diagonal entry at $v$ is twice the number of chosen sides containing
$v$. An off-diagonal entry is at most $4.5$ for adjacent sites and
at most $5$ for nonadjacent sites. To check this, restrict each column
of $2I+A$ to a chosen side. A column indexed inside has entries $2,1$
on one matched pair and zero elsewhere. A column indexed outside
has a single one on each pair.
Two different inside columns give the mixed entry $5/2$ if matched
and zero otherwise. For an inside and an outside column the entry is
$1/2$ if adjacent and at most one otherwise. Two outside columns give
at most two, and at most one for nonadjacent indices, since in that
case the two common neighbors are inside. Adjacent sites differ
in four coordinates and nonadjacent distinct sites in two. These
counts give the asserted bounds.

Write $L=\sum_v p_v^2$. The last term of \eqref{eq:rough} is at most
$(1-\sum_{v\in H}p_v^2)/4$ since $b\ge\sum_{v\in H}p_v^2$.
Averaging, and pairing the missing diagonal contributions with this
error, gives
\begin{equation}\label{eq:collision}
 \frac{\beta_{10}-25/16}{h^2}\le\frac{79}{64}-\frac34(1-L).
\end{equation}
In detail, if $J_0=\sum_H\sum_{v\notin H}p_v^2$, the five $Q_H$
sum to at most $10L-2J_0+5(1-L)$ and the five errors to at most
$(5-5L+J_0)/4$.

For $D\le-1/6$ this suffices for the upper bound, since $U(0)\le V_D(0)$.
Henceforth $-1/6\le D\le1/2$. The proposed maximum is at least
$\max(V_D(0),Z_D)\ge63/64$. We may consequently suppose
$(\beta_{10}-25/16)/h^2\ge63/64$. Thus $L\ge2/3$. Translate a site
of maximum $p$ to the center $0$. It has mass $1-\tau\ge L$ and
belongs to all five chosen sides. Let $P$ and $Q$ denote the total
$p$-masses on its five neighbors and the ten pair sites,
respectively, so $\tau=P+Q$.

The mixed entries with the center are at most $4.5$ on neighbors
and two on pairs. Indeed the latter share three inside positions
with the center and are unmatched there. The diagonal entries away
from the center are at most six. For the errors in \eqref{eq:rough}
use the pair containing the center to lower bound $b$.
The resulting average gives
\begin{align*}
 \frac{\beta_{10}-25/16}{h^2}+\frac{49}{64}
 &\le\frac{10(1-\tau)^2+2(1-\tau)(4.5P+2Q)+6\tau^2}{5}
            +\frac{5\tau-P}{20}\\
 &\le 2-2\tau+1.4\tau^2 .
\end{align*}
Since $2\tau-1.4\tau^2>1/4$ at $\tau=5/36$ and the function
increases up to $1/3$, we have
\begin{equation}\label{eq:tau}
                         \tau<5/36 .
\end{equation}

\subsection{The five cuts with a common center}

Use $z$ for the weight of the center, $y_i$ for the five neighbors,
$x_{ij}$ for the ten pairs, and $y,x$ for the respective group means.
Write $s_i=\sum_{j\ne i}x_{ij}$. Denote the $p$-mass on neighbor
$i$ by $p_i$ and the sum of the $p$-masses on pairs containing $i$
by $q_i$. Set $e_i=p_i-P/5$ and $f_i=q_i-2Q/5$.
Let $t_i=w(H_i)-5$ with mean $t$. From \eqref{eq:simplex},
\begin{align}
 z&=5/8+h(-25/16+P+2Q),\notag\\
 x&=5/8+h(7/16-0.4P-0.5Q),&
 y&=5/8+h(-9/16+0.6\tau),\label{eq:means}\\
 s_i&=4x-3he_i,&
 y_i&=y-h(2e_i+f_i),\notag\\
 t_i&=t+h(e_i-f_i),&
 t&=h(0.5-0.8P-0.4Q).\notag
\end{align}
In particular $t_i=h(1/2-P+p_i-q_i)\ge h(1/2-\tau)$.
The range of the ten pair weights is at most $2h\tau$, since the
center column vanishes there. Each pair site has weight at least
$m-2h\tau\ge h/2$.

\begin{lemma}\label{lem:heavyprofile}
One has $\beta_{10}\le zy+3x^2-xt$.
\end{lemma}
\begin{proof}
In the heavy side $H_i$ take the six pairs avoiding $i$. They form
three disjoint edges with mean endpoint weight $A_i=x+he_i/2$.
Write their largest endpoint weight as $A_i+\delta_i$ and let
$R_i$ be the sum of their squared deviations from $A_i$.
Then $R_i\le12h\tau\delta_i$. Indeed the variance in an interval
is at most the product of the distances from the mean to the two
endpoints, by averaging $(v-\min)(\max-v)\ge0$.
Put $S=\sum_{j<k}(x_{jk}-x)^2$. Counting incidences gives
\[
  \sum_i R_i=3S-\tfrac32h^2\sum_i e_i^2 .
\]
The cost of all Petersen edges is
$15x^2+(S-9h^2\sum e_i^2)/2$. To see this, subtract pairs of sites
sharing a symbol from all pairs of distinct sites.

In each $H_i$ trim $t_i$ opposite the largest of the six endpoints.
The five costs sum to at most
\begin{equation}\label{eq:trim}
 5(zy+3x^2-xt)+S/2-5h^2\sum_i e_i^2
       +\tfrac12 h^2\sum_i e_i f_i-\sum_i t_i\delta_i.
\end{equation}
For two different indices, the six-site lists have three sites in
common. The mean of their common part lies within $\delta_i$ of
$A_i$, since both triples have mean at most $A_i+\delta_i$.
Thus the five intervals $[A_i-\delta_i,A_i+\delta_i]$ intersect
pairwise and have a common point. Subtracting it and using
$\sum f_i=0$ gives
\[
 \tfrac12 h^2\sum_i e_i f_i
   =h\sum_i A_i f_i\le0.6hQ\sum_i\delta_i .
\]
By \eqref{eq:tau}, $t_i\ge(2\tau+0.6Q)h$.
Hence $\sum_i(t_i-0.6hQ)\delta_i\ge\sum_i R_i/6$.
Substitution in \eqref{eq:trim} proves the lemma.
\end{proof}

\begin{lemma}\label{lem:lightprofile}
Either $(\beta_{10}-25/16)/h^2\le Z_D$, or with $s=Q+2P/3$
we have
\[
  (\beta_{10}-25/16)/h^2\le\min\big(U(s),V_D(s)\big).
\]
\end{lemma}
\begin{proof}
Start with the light side, which costs $F_i=\sum_{j\ne i}y_j x_{ij}$.
Add from $z$ first at unit price $5y-y_i$. If more is required,
add from one of the six pair sites avoiding $i$. Their average price
into the light side is $(5y-y_i+s_i)/2$. Each has sufficient weight
and none sees the center. Thus, writing $v_+=\max(v,0)$,
\[
 \beta_{10}\le F_i+t_i(5y-y_i)
      +(t_i-z)_+(s_i-5y+y_i)/2 .
\]
Averaging the first two terms over $i$ gives
\[
 4y(x+t)+\frac{h^2}5\sum_i(8e_i^2+2e_i f_i-f_i^2)
 \le4y(x+t)+1.44h^2P^2.
\]
Here $\sum e_i^2\le4P^2/5$. For the last term use
\[
 \frac{t_i-z}{h}=D-2\tau+p_i-q_i,\qquad
 \frac{s_i-5y+y_i}{2h}
 =2(1-P-1.1Q)-2.5e_i-0.5 f_i\le2 .
\]
Its average divided by $h^2$ is at most $2(D-2\tau)_++0.4P$.
Expanding \eqref{eq:means} gives
\begin{align}
 \frac{\beta_{10}-25/16}{h^2}
 &\le V_D(0)+(2.4D+0.4)P+(1.8+1.2D)Q
     \label{eq:pad}\\
 &\hspace{12mm}{}-1.44P^2-5.04PQ-2.16Q^2+2(D-2\tau)_+.\notag
\end{align}
If $D\ge2\tau$, this is at most $V_D(0)+2D=Z_D$.
Otherwise it is at most $V_D(s)$, since $D\le1/2$ gives
$2.4D+0.4\le(2/3)(1.8+1.2D)$. On the other hand
\cref{lem:heavyprofile} gives
\[
 \frac{\beta_{10}-25/16}{h^2}\le
 \frac{79}{64}-2P-2.95Q+0.76P^2+2.44PQ+1.75Q^2
 \le U(s).
\]
The last difference is $P(1/30+4P/225-8Q/75)$, nonnegative
by \eqref{eq:tau}. This proves the alternatives.
\end{proof}

\subsection{Optimizing the scalar bound}

On $[0,5/36]$, $U$ is decreasing and $V_D$ is increasing for
$-1/6\le D\le1/2$. For $s\ge0.08$ the minimum is at most $U(0.08)$,
which is covered by the right side of \eqref{eq:profile}. Indeed
$U(0.08)\le Z_D$ if $D\ge0.06$ and $U(0.08)<V_D(0.08)$ otherwise.
This proves the upper bound.

For $D\le-1/6$ the maximum is $U(0)$. For $D>-1/6$ the intersection
is parametrized by
\begin{equation}\label{eq:arc}
 D=D(s)=\frac{-1/4+4.75s-3.91s^2}{1.5-1.2s}.
\end{equation}
This increases on $[0,0.08]$, by differentiation, and
$U(s)-Z_{D(s)}$ decreases through zero between $0.077$ and $0.078$.
After this crossing $Z_D$ dominates. The bounds on $h$ follow from
$h=5/(8(33/16-D))$.

\subsection{Attainment on the three arcs}

On the first and last pieces put all $p$-mass at the center.
On the middle piece use the $s$ of \eqref{eq:arc}. Put $1-s$ at
the center, zero on its neighbors and $s/10$ at each pair site.
In all cases $p$ vanishes at some site. Thus the maximum independent
mass is exactly $a$. The weights in the three groups are constant
by symmetry. We have
\[
 t=x-3y/2+z/2,\qquad
 A_1=zy+3x^2-xt,\qquad A_2=4y(x+z)+2(x+y)(t-z).
\]
The desired cost is $A_1$ on the first two pieces and $A_2$ on the
last, by \eqref{eq:means}. The heavy trimming has cost $A_1$.
On the last piece $t\ge z$, and filling the light side first
from $z$ and then from a pair costs $A_2$.

Let $b=y/x$ and $d=z/x$. On the outer two pieces $d=2b-1$ and
$b=(10-9h)/(10+7h)$. This gives $5/8\le b\le1$ on the first
and $1/2\le b\le3/5$ on the last. On the middle piece
$A_1=4y(x+t)$ gives
\[
 d=\frac{4-13b+12b^2}{1+2b},\qquad
 b=\frac{1.5-D+0.6s}{2.5-D-0.5s}\in[3/5,5/8].
\]
The inclusion follows from $-1/6+(73/30)s\le D(s)\le(9/4)s$,
obtained by clearing the positive denominator in \eqref{eq:arc}
for $0\le s\le0.08$.

We verify that no other half is cheaper by a small integer calculation.
Use a cost-nonincreasing transfer as in the proof of \cref{th:cl}
until at most one site is partial. For each of the $2^{16}$ masks
$S$ of whole sites, designate any site $i$ outside it for the remaining
mass, possibly zero. Let $n_z,n_y,n_x$ count the three types in $S$,
and let $u,v$ count, respectively, the edges between two pair sites
and those between a pair and a neighbor in $S$. Let $B_i$ be the
weight of the neighbors of $i$ in $S$. Put
\begin{align*}
 R&=(1-2n_z)z+(5-2n_y)y+(10-2n_x)x,\\
 G&=2(ux^2+vxy+n_z n_y zy)+RB_i-2A_j ,
\end{align*}
where $j=1$ on the first two pieces and $j=2$ on the last.
We must check $G\ge0$ whenever $R\ge0$ and $2w_i-R\ge0$.
There are 4,102 distinct records of the three site counts, two edge
counts, type of $i$ and three counts defining $B_i$.

For an interval $[a_0/b_0,a_1/b_1]$ set
$X=b_0 l+b_1 k$ and $Y=a_0 l+a_1 k$ for $l,k\ge0$ of positive sum.
Use $(x,y,z)=(X,Y,2Y-X)$ on the first and last pieces. In the middle use
\[
 (x,y,z)=\big(X(X+2Y),Y(X+2Y),4X^2-13XY+12Y^2\big).
\]
The ratio $Y/X$ covers the interval, and scaling all weights preserves
the test. For each record either $G$ has nonnegative coefficients,
or one of $R,2w_i-R$ has nonpositive coefficients with at least one
strictly negative. In the second case the record is infeasible for
$l,k>0$, and we check the two endpoints separately. The counts
in these two categories are $(3666,436)$, $(3672,430)$ and
$(3596,506)$ in order. The accompanying checker enumerates all masks
and performs these operations. This proves attainment.

\subsection{Uniqueness on the host}
For the first piece, \eqref{eq:collision} forces $L=1$ when $h>0$.
In the branch $D\ge2\tau$ of \eqref{eq:pad}, both linear coefficients
after adding $2(D-2\tau)$ are strictly negative, so equality requires
$\tau=0$. Otherwise equality is possible only at the intersection
$U(s)=V_D(s)$, since one function strictly decreases and the other
strictly increases. For $s\ge0.08$ the earlier alternative using
$D\ge0.06$ is strict, or the intersection occurs before $0.08$.

At the intersection the last comparison with $U(s)$ forces $P=0$.
By \eqref{eq:tau} we have $t_i>(2\tau+0.6Q)h$ for all $i$.
Equality in \cref{lem:heavyprofile} therefore forces every $\delta_i=0$.
The overlapping six-site lists give constant pair weights. Since now
$e_i=0$, the light-side average before \eqref{eq:pad} loses exactly
$h^2\sum f_i^2/5$ relative to its upper bound. Equality forces all
$f_i=0$. Thus the neighbor weights are constant too. The identity
$3hp=a\mathbf1-Aw$ makes $p$ constant on pairs. This is precisely
the second construction. Both possibilities occur when
$U(s)=V_D(s)=Z_D$, and coincide at $s=0$ at the first transition.
This completes the proof of \cref{th:smallprofile}.

The endpoint $a=16/5$ gives $\Phi(a)=44/25$ in these units.
The next interval $16/5<a<4$ has a different constraint. The
nonnegativity of the weights no longer follows from the neighborhood
bounds, and independent sets of four sites may be active.
\section{Maps with a small edge error}\label{sec:robust}

We prove \cref{th:robust}. Return to mass ten, and delete zero
weights in the source graph. Put $B_*=\min e(f)$ there and
$b=2-B_*$. We need only consider $b\le10^{-13}$, possibly negative.
The hypothesis on the map allows edges of weight at most $10^{-13}$
to violate adjacency. Proportional lifting still works if we add
this amount to the cost on the host. Thus the original fibre masses
on $\Cl$ give minimum at least $2-\rho$, where $\rho=2\cdot10^{-13}$.

\subsection{Localizing the fibre masses}
We first recover the exact caps \eqref{eq:caps} at a small cost.
Razborov's bound as in Section 2 gives $\alpha\le4+\rho$.
If a site has mass $s>2+3\rho$, put $t=5-s$. Its exterior
nonneighbors have mass at least $t+1-\rho\ge4t/3$. After rescaling
them to mass four their degrees are at most
$4(4+\rho-s)/(t+1-\rho)\le2$. Thus \cref{lem:three} gives cost
at most $2(t/3)^2<2-\rho$, a contradiction.
Mix the fibre vector with proportion $10^{-12}$ of the uniform
vector. Its independent mass and largest site now satisfy
\eqref{eq:caps}, since the uniform values are $25/8$ and $5/8$.
Any group mass changes by at most $10^{-11}$. Clipping a half to
the old capacities loses at most this much mass, and refilling costs
at most five per unit. Thus for the mixed weights every half costs
at least $2-\varepsilon$, where $\varepsilon=10^{-10}$.

We detail the effect of this relaxation on the proof.
In \cref{lem:bits} the lower bounds for $E_i$ lose at most
$4\varepsilon$, since the initial factor $2$ becomes
$2-\varepsilon$ and $1+t_i/(5-M)\le4$. The bound for $F_i$ loses
$\varepsilon$, hence the sum bound loses at most $5\varepsilon$.
In \eqref{eq:cycle-ineq} the loss is at most $2\varepsilon$.
Consequently all direct quadratic premises in \cref{sec:cert} are
at least $-100\varepsilon$, including the tangents with $k^2\le25$.
The linear premises are unchanged. If $N$ is the sum of the
multipliers on direct quadratic premises at a leaf, the checker verifies
\[
                        10^8\max_{ij}M_{ij}+2N<0 .
\]
This is exactly the test for the nonnegative combination
$Q+10^{-8}N$. Hence the same middle region is excluded.

For the small-site case of \cref{lem:small}, the odd orientation
still gives $10-20\varepsilon\le6.43^2/4-1.05$, impossible.
In the even orientation \eqref{eq:even} loses $5\varepsilon$ in
the lower bound for $F$, so $D\le2.32$ still holds.
We have $r_i\le5-(4-2\varepsilon)/m<K$. Both lower bounds in
\eqref{eq:tangent} lose at most $20\varepsilon$. The smallest
margin in the endpoint comparisons with $U$ is greater than $0.04$.
Thus $D<0.1$, and the variance comparison gives
\[
 20\varepsilon\ge D/2-0.15D^2+z(6-1.6D-1.6z)+R/(4K)-5R^2/12
 \ge 0.48\abs D+3z+0.07R.
\]
For negative $D$ use $\abs D\le z$. We have used $R<0.4$ and
$z\le1.01$. The mass outside the Petersen core is
$D+2z<56\varepsilon$ and its core weights have range at most
$R/3<100\varepsilon$.

In the pentagon case \eqref{eq:sum} has left side
$-10\varepsilon$. First $\sum u_i^2\le10\varepsilon$, hence
$W\le\sum u_i\le\sqrt{50\varepsilon}<0.001$. Repeating the estimate
now gives $q_i\le0.81$ and $c_i\ge1.799-q_i$. Thus the coefficients
of $b_i$ and $z$ in \eqref{eq:sum} are at most
$-1.59+q_{i-1}+q_{i+1}$ and $-9+4\sum q_i$, respectively.
Using $x+y\le0.81+xy/0.81$ on $[0,0.81]$ gives
\[
 -10\varepsilon\le -0.78B-0.9z+
              \left((B+2z)/0.81-16/11\right)P .
\]
It follows that $W<14\varepsilon$. Each $p_i$ is within $W$ of two.

Return to the original fibres. In either case place all remaining
sites, of total mass less than $6\cdot10^{-9}$, in one core class.
In the pentagon case group $a_i$ with $c_i$ as before. We now have
a labeling by $C_5$ or the Petersen graph, with each class within
$10^{-6}$ of balance. Call an edge \emph{extra} if its labels are
equal or nonadjacent, and a prescribed edge \emph{missing} if absent.
Extra edges weigh at most $10^{-13}+10\cdot6\cdot10^{-9}<10^{-7}$.
This argument gives no direct bound on missing edges.

\subsection{Two averages and a repair}
We give the local argument, including the constants, since small
errors in the map could otherwise increase the final answer.
For the Petersen labeling we also allow five exceptional classes
$U_i$ of masses $y_i$, total $Y$, attached to the four pairs
containing $i$ and with no edges among them in the model.
Take $Y=0$ initially and always in the pentagon case. Let $M$ be
the missing weight between core classes and $L$ the total extra
weight. Whenever core classes are within $0.01$ of balance and
$Y\le0.003$, we claim
\begin{equation}\label{eq:repair}
                   b\ge0.09(M+Y)-L.
\end{equation}

For $C_5$ write the masses as $x_i=2+v_i$. Take an ordered nonedge
$i,j$ of distinct labels in full. Fill $5-x_i-x_j$ uniformly
from the neighbor of $i$ not adjacent to $j$. The mean model cost
over the ten choices is
\[
 \frac1{10}\sum_{i,j} x_i(5-x_i-x_j)
       =2-\frac1{20}\sum_{i,j}(v_i+v_j)^2 .
\]
Each prescribed edge occurs twice with fraction at least $0.45$.
For Petersen use a variant of \cite[Lemma 6.1]{ny}. For each of
the twenty orders $i\ne j$ take $U_i$ and all three core classes
avoiding $i,j$. Write $3+d_{ij}$ for the combined mass of the
three. Take $(2-d_{ij}-y_i)/3$ uniformly from each of the three
classes $jk$ with $k\ne i,j$. Each sees one full class. Each
prescribed core edge occurs for four orders with fraction at least
$0.6$. As $\sum_{i\ne j}d_{ij}=-6Y$ and $\abs{d_{ij}}\le0.03$,
the mean model cost is
\[
 \frac1{20}\sum_{i\ne j}(2-d_{ij}-y_i)(1+d_{ij}/3)
 =2-Y/10-\frac1{60}\sum_{i\ne j}(d_{ij}^2+y_i d_{ij})
 \le2-0.09Y.
\]
Subtracting the tested missing edges and allowing all extra edges
proves \eqref{eq:repair}. Initially $M<2\cdot10^{-6}$.

Mark every vertex incident with discrepancies of mass at least
$0.002$. The total marked mass is at most $2(M+L)/0.002<0.003$.
Keep all unmarked labels. For each marked vertex record the labels
where its unmarked neighbors weigh more than $0.002$. These labels
are independent in the core model. Otherwise triangle freeness would
force more than $0.002^2$ missing weight. If they lie in a model
neighborhood, give the vertex the corresponding core label. This
always works for $C_5$. In the Petersen case an intersecting family
of pairs either lies in a triangle of pairs (a neighborhood) or in
a star. Use $U_i$ for a star through $i$ if necessary.

Use $M,L,Y$ now for the new labeling. Two unmarked vertices with
equal or nonadjacent labels share an actual neighbor, since a common
neighbor class originally weighed at least $0.99$ and each vertex
missed less than $0.002$ there. Thus each extra degree is at most
$10\cdot0.002+0.003=0.023$. On every extra core edge the two
missing core degrees sum to at least $0.99$, by a common neighbor
class in the new model. Integrating over extra core edges bounds
their weight by $2\cdot0.023M/0.99$. Hence
\[
 L\le0.05M+0.023Y,\qquad b\ge0.04(M+Y).
\]
In particular $b\ge0$.

\subsection{Balance and equality}
Every individual model test above costs at least $2-b-L\ge2-3b$.
For $C_5$ put $r=\max_i\abs{v_i}\le0.01$. Expanding gives
$v_i+2v_j\le3b+2r^2$. The ten left sides sum to zero. Using both
orders gives $r\le9(3b+2r^2)$ and hence $r\le34b$.
For Petersen the individual costs give $d_{ij}\le9b$ when
$d_{ij}\ge0$. Since the ten unordered values sum to $-3Y$, each
is at least $-3Y-81b\ge-156b$. Let $T$ be the Petersen adjacency
matrix and $x$ the vector of core masses. Then
$d=T(x-\mathbf1)$ and $T^2=2I-T+J$ by counting common neighbors.
Its eigenvalues have absolute value at least one, so
$\sum\abs{x_{ij}-1}\le\sqrt{10}\,\|d\|_2\le1560b$.

Reassign the exceptional vertices and rebalance the core, splitting
vertices into independent twins if needed. The moved mass is at most
$(1560+25)b$, and each unit costs at most ten in incident edges.
The remaining discrepancies cost at most $M+L$. The total is less
than or equal to $20000b$. Dividing all costs by 100 proves the
claimed stability estimate. At $b=0$ no mass moves, and all required
edges are present with no extras on the positive support. The converse
and the finite rounding assertion follow as in the proof of
\cref{th:cl,cor:unweighted}.
\section{A finite criterion for the general problem}\label{sec:finite}

We return to probability weights. Write $c=1/50$. Call a graph
\emph{far} if every vertex map into $\Cl$ has defect greater than
$10^{-15}$. For an unweighted graph use uniform weights and omit the
weight vector from $\beta$. The following test concerns a single order.
Its margin is essential to the argument.

\begin{theorem}\label{th:test}
Let $k\ge10^{32}$ be even. Suppose that every far triangle-free
graph $H$ on $k$ vertices satisfies
\begin{equation}\label{eq:test}
                   \beta(H)\le c-3/\sqrt{k}.
\end{equation}
Then every finite triangle-free graph with arbitrary probability weights
has $\beta\le c$. If $\beta\ge c-1/(4\sqrt{k})$, its distance in
edits to a balanced pentagon or Petersen blow-up, allowing twin
splitting, is at most $20000(c-\beta)$.

Conversely, if the bound $\beta\le c$ holds universally with the
stated edit estimate in some fixed positive window below $c$, then
\eqref{eq:test} holds for all sufficiently large even $k$.
\end{theorem}

For even $k$ the test uses ordinary $k/2$-sets by rounding.
No instance of this universal test at a qualifying order is verified
here. The converse assumes stability as well as the bound.
We first control how much the optimum can drop upon sampling.

\begin{lemma}\label{lem:sample}
Let $\nu$ be the empirical distribution of $k$ independent draws
from $w$ on any finite simple graph $G$. Then
\[
          \mathbb E\beta(G,\nu)\ge\beta(G,w)-5/(2\sqrt{k}).
\]
\end{lemma}
\begin{proof}
Write $A$ for the adjacency matrix and $B=A-J/2$, with $J$ all ones.
For a probability vector $u$ let $H(u)$ denote its feasible halves.
Set
\[
 D=\sup_{|z|\le w+\nu,\ |t|\le1}(\nu-w)^T(Bz-t\mathbf1)_+ ,
\]
where the absolute value and positive part act coordinatewise.
For any $y\in H(\nu)$ there exists $x\in H(w)$ such that
\[
          \max_{|z|\le w+\nu}(x-y)^TBz\le D.
\]
Indeed minimize the left side over $x$. By finite minimax applied to
the vertices of the two polytopes we may interchange the extrema.
For fixed $z$ put $p=-Bz$. The inner value is bounded by the difference
of the support functions of $H(\nu)$ and $H(w)$ at $p$. Filling
coordinates in decreasing order of $p$ gives, since $\|p\|_\infty\le1$,
\[
 \max_{v\in H(u)}p^Tv
   =\min_{|t|\le1}\{t/2+u^T(p-t\mathbf1)_+\}.
\]
Using a minimizing threshold for $w$ in both terms bounds the
difference by $D$. Now $z=x+y$ is admissible and the constant matrix
cancels, so $2(e(x)-e(y))\le D$. In particular $y$ may be a
sample-dependent minimizer.

Let $\nu'$ be an independent copy. Taking expectation in $\nu'$
inside the objective first, moving the supremum inside that
expectation and enlarging the box gives
\[
 \mathbb E D\le
 \mathbb E\sup_{|z|\le u,\ |t|\le1}(\nu-\nu')^T(Bz-t\mathbf1)_+,
 \qquad u=w+\nu+\nu'.
\]
Independently exchanging the two observations in each pair leaves
$u$ fixed. Equivalently, insert independent random signs $\sigma_i$
on the paired differences. Split the supremum of the sum into two
suprema. By symmetry it suffices to bound, conditional on both samples,
\[
 \mathbb E_\sigma\sup_{|z|\le u,\ |t|\le1}
      \sum_{i=1}^k\sigma_i((Bz)_{X_i}-t)_+
\]
by $5\sqrt{k}/2$, where $X_i$ are the first observations.
Removing the positive parts can only increase this expectation.
Indeed averaging over one sign gives half the supremum over two
parameter choices of $r+r'+s_+-s'_+$, where $r,r'$ collect the
other terms. Replace the last difference by $|s-s'|$ and exchange
the choices if needed. This is exactly the average for the identity
function. Repeat for all signs. The resulting expectation is at most
\[
 \mathbb E_\sigma\Big|\sum_i\sigma_i\Big|
   +\sum_j u_j\mathbb E_\sigma\Big|\sum_i\sigma_i B_{X_i j}\Big|
 \le \sqrt{k}+3\sqrt{k}/2
\]
by the second moments. Dividing by $k$ and counting both samples
gives $\mathbb E D\le5/\sqrt{k}$ as required.
\end{proof}

\begin{proof}[Proof of \cref{th:test}]
Suppose $\beta(G,w)\ge c-1/(4\sqrt{k})$. We first seek a labeling by
one of the two models such that
\begin{equation}\label{eq:coarse}
 \text{each mass is within }5\cdot10^{-4}\text{ of balance, and
 total discrepancy is at most }2\cdot10^{-8}.
\end{equation}
Here discrepancy counts missing and extra unordered pairs together.
If this holds we can start directly at the marking step in
\cref{sec:robust}. In mass-ten units $M+L\le2\cdot10^{-6}$,
so marked mass is at most $0.002$ and core masses after relabeling
are within $0.007$ of balance. All the remaining estimates apply.

Suppose \eqref{eq:coarse} fails for every labeling. Take the random
graph $H$ on the $k$ sample positions, joining them according to their
values in $G$. Repeated values give independent twins, so
$\beta(H)=\beta(G,\nu)$. Consider an ordered list of sample positions,
one for each of the $r=5$ or $10$ model labels, allowing repeats.
Label a vertex by matching its adjacency to these representatives
against the rows of the model adjacency matrix. The rows are distinct.
Use the first label if there is no match. We claim that with probability
at least $1-1/\sqrt{k}$ no list gives, on the sample,
\begin{equation}\label{eq:fine}
 \text{mass errors at most }2\cdot10^{-4}
       \quad\text{and discrepancy at most }10^{-9}.
\end{equation}

Fix the list of indices and condition on their values. The rule now
labels all of $G$. The remaining $m\ge k-10$ observations are
independent. If a true mass error exceeds $5\cdot10^{-4}$, then
\eqref{eq:fine} requires deviation at least $0.00029$ in that class
on the remaining draws. Hoeffding's inequality bounds its probability
by $2\exp(-2m(0.00029)^2)$. Otherwise the true probability of a
discrepancy on an ordered pair exceeds $4\cdot10^{-8}$. Randomly
pair the remaining positions, leaving one out if necessary. Given
a sample satisfying \eqref{eq:fine}, the expected discrepancy count
in the pairing is at most $10^{-9}k^2/(m-1)$, since each pair
appears with probability at most $1/(m-1)$. Thus with conditional
probability at least $1/2$ the count is at most $3\cdot10^{-9}k$.
Before conditioning on those remaining observations the count is
binomial with mean greater than $1.9\cdot10^{-8}k$. The lower
half-mean Chernoff bound gives probability at most
$\exp(-1.9\cdot10^{-8}k/8)$ for such a count. In either case
a union bound over both models and lists gives at most
$4k^{10}\exp(-10^{-9}k)<1/\sqrt{k}$, proving the claim.

On the event that no list succeeds, we must have
$\beta(H)\le c-3/\sqrt{k}$. Indeed a violation would give a map of
defect at most $10^{-15}$ by hypothesis. By \cref{th:robust} the
sample would then be within $\eta=60000/\sqrt{k}\le6\cdot10^{-12}$
of a balanced model after splitting. Choose a representative
independently by weight in each of its classes. The expected mass
whose row disagrees in at least one entry is at most $2r\eta$, by
summing the incident discrepancy masses and dividing by class mass
$1/r$. Some choice therefore mislabels at most $2r\eta$ mass.
The rule uses only the original positions, even if a vertex split.
Changing those labels increases discrepancy by at most $2r\eta$,
and changes any mass by at most that much. This proves
\eqref{eq:fine}, a contradiction.

Using $\beta(H)\le1/8$ on the exceptional event gives
\[
 c-\frac{11}{4\sqrt{k}}\le\mathbb E\beta(H)
     \le c-\frac3{\sqrt{k}}+\frac1{8\sqrt{k}},
\]
impossible. The lower bound is \cref{lem:sample}.
Thus \eqref{eq:coarse} holds and the local argument proves the result.

For the converse, a violation of \eqref{eq:test} at large enough $k$
would be within $60000/\sqrt{k}$ of a balanced model after splitting.
Choose one twin independently for each original vertex according to
relative weight. Map to the model label of the chosen twin and
embed the model in $\Cl$. The expected defect is at most the edit
cost, eventually below $10^{-15}$. This contradicts farness.
\end{proof}

\section{Reproducibility}
The integer certificate and the two checkers are archived at
\url{https://doi.org/10.5281/zenodo.25311955}.
Extract the archive. From the directory containing the three files, run
\begin{verbatim}
python3 -B -I -S erdos128_clebsch.py
python3 -B -I -S erdos128_profile.py
\end{verbatim}
The checkers use only the Python standard library (version 3.10 or
later, with assertions enabled). The SHA-256 digest of the data file,
split across two lines, is
\begin{verbatim}
77e9ccd3cfdd8b7c729dd191bebe26e1
66ebc161606b963f84191d5af377ef75
\end{verbatim}
The first checker verifies the signs even with the slack in
\cref{sec:robust}, the branching cover
and the neighborhood identities used to construct the pentagon
premises. The second verifies all three arcs in \cref{sec:profile}
directly from the graph. The implications from \eqref{eq:stand} to the inequalities
and the local arguments are mathematical proofs in the text.
The integer calculation alone does not constitute a formalization
of these theorems in a proof assistant.

\medskip
\noindent\textit{Use of artificial intelligence.}
AI assistants contributed to the literature search, mathematical
arguments, computation, verification, review and writing. The proof
uses the archived integer data. No independent
human review is claimed.

\enlargethispage{2\baselineskip}
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}